\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Rank-two matrix completion over the integers and infinite fields}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{question}{Question}

\theoremstyle{remark}

\definecolor{ink}{HTML}{185C62}

\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}\newcommand{\SL}{\mathrm{SL}}\newcommand{\mr}{\operatorname{mr}}

\title[Rank-two matrix completion]{Rank-two matrix completion over the integers and infinite fields}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
Every affine scheme of finite type over the integers is a smooth
image of a binary rank-two completion scheme, with rational fibres of
dimension four. It is onto over each local ring with
infinite residue field. Rational rank two is equivalent to rational
polynomial feasibility even with rank two at every place and a given
integral completion of rank three. Even with these promises,
binary rank-two completion is computably enumerable complete over
each nonzero finitely generated $\Q$-algebra. Over the integers the binary
problem is in polynomial time at rank one, NP-complete at rank two
and computably enumerable complete at every fixed higher rank.
Rank two stays NP-complete for arbitrary integer pins, with an optimal bit bound.
The monadic second-order theory of the integer plane with all fixed
signed areas is decidable. One variable-area comparison interprets full
second-order arithmetic. A sparse matrix records
chromatic number through minimum rank over localizations.
\end{abstract}
\maketitle

\section{Universality in rank two}\label{sec:fields}
A partial matrix specifies some of the entries of a finite rectangular matrix. Each
unspecified position can be filled independently. For an integral domain $R$, let
$\mr_R(M)$ be the least fraction-field rank of a completion with entries in $R$. Binary
prescriptions refer to the specified entries; the unspecified entries range over the
entire domain.

For a partial matrix $M$ over $\Z$, write $V_M$ for the affine scheme with one coordinate
per unfilled entry and with ideal generated by all $3\times 3$ minors. Its points over a
field are the completions of rank at most two.
\begin{theorem}\label{thm:field}
Let $X$ be an affine scheme of finite type over $\Z$. There is a finite partial matrix $M$
with prescribed entries in $\{0,1\}$ and a specified $2\times2$ identity minor for which
$V_M\to X$ is a smooth surjection over $\Z$. Its geometric fibres are integral and
rational. For every infinite field $K$, $V_M(K)\to X(K)$ is surjective. One can choose
$V_M$ to be an open subscheme of $X\times\mathbf P^2\times(\mathbf P^2)^\vee$ meeting
every geometric fibre densely. For integral $X$, its function field is purely
transcendental of transcendence degree four over the function field of $X$. Every matrix
produced has minimum rank exactly three over $\Z$ and $\mathbb F_2$.
\end{theorem}
More generally the construction takes integer polynomial equations, represented by
arithmetic circuits, to a partial matrix of polynomial size. Over every infinite field, in
any characteristic, its rank is two exactly when the input has a solution, and otherwise
its minimum rank is three.

\begin{proof}
First encode arithmetic in a projective plane. Take three labelled points $P_1,P_2,P_3$,
the opposite lines $L_i$, and a fourth point $E$. Impose $P_i\in L_j$ for $i\ne j$,
$P_i\notin L_i$ and $E\notin L_i$. The points are noncollinear and $E$ is off the sides.
There are unique projective coordinates in which the $P_i$ are the coordinate points and
$E=[1:1:1]$. Let $P_3=O$ be the affine origin with $L_3$ at infinity, and call $P_1,P_2$
the horizontal and vertical points at infinity.

Joins with these points draw horizontal and vertical lines. Drawing those through $E$ and
intersecting with the axes gives $(1,0)$ and $(0,1)$. Their join meets $L_3$ in
$J=[-1:1:0]$. For every scalar $s$, introduce $X_s=(s,0)$ on the horizontal axis, off
$L_3$. Its join with $J$ meets the vertical axis at $Y_s=(0,s)$. Horizontal and vertical
lines through $Y_t$ and $X_s$ determine $A_{s,t}=(s,t)$. All constructions are unique for
every value of the scalars, including $0$ and $1$ and in characteristic two.

To impose $u=s+t$, join $A_{s,t}$ to $J$ and require incidence with $X_u$. To impose
$u=st$, join $O$ to $A_{1,t}$ and require incidence with $A_{s,u}$. Constants $0,1$ are
the distinguished axis points; negation uses the equation $s+t=0$. Repeated uses of a
scalar share its point. Writing coefficients in binary takes only polynomially many
addition gates. Every join or meet uses a pair whose distinction is automatic in the
normalized frame, since its affine formula is defined over $\Z$ in all scalar values.

Consequently the scheme of framed incidence realizations, including the required
nonincidences, is $X\times\mathrm{PGL}_3$. This assertion holds scheme-theoretically:
normalizing the frame and reading the horizontal coordinates give regular inverse maps,
and each final incidence restricts to precisely the indicated arithmetic equation. For a
variety presented over $\Q$, clear the finitely many rational denominators and take the
generic fibre of the resulting construction.

\smallskip
\noindent\emph{Binary pins.}
An incidence has value one. To impose $P\notin L$, choose labels
$Q\in L$ and $H$ through $P,Q$. Require $P\ne Q$ and $H\ne L$.
Indeed, $P\in L$ would give two different joins of the same pair.
We enforce distinctness of two point rows by two new columns
pairing with them as $I_2$, and dually for two line columns.
The two tests admit unique solutions whenever the corresponding
vectors form a basis. The following diagram shows both tests.

\begin{center}
\begingroup\setlength{\fboxsep}{8pt}\fcolorbox{ink!35}{ink!2}{%
\begin{minipage}{0.92\linewidth}
\centering
\begin{minipage}[c]{0.36\linewidth}
\centering\setlength{\unitlength}{1mm}
\begin{picture}(46,27)
\color{ink}\linethickness{0.5pt}\put(1,5){\line(1,0){42}}\put(9,2){\line(1,1){23}}
\put(12,5){\circle*{1.6}}\put(27,20){\circle*{1.6}}
\color{black}\put(8,6){$Q$}\put(29,19){$P$}\put(41,7){$L$}\put(33,24){$H$}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{0.59\linewidth}
$Q\in L,\quad P,Q\in H$\smallskip

On rows $P,Q$, two private columns pin $I_2$. On columns $H,L$, two private rows pin
$I_2$. The two dual bases certify $P\ne Q$ and $H\ne L$.
\end{minipage}
\end{minipage}}\endgroup
\end{center}

No new projective labels are needed. Put $H_i=EP_i$ for $i=1,2$.
Each column of the following table supplies both witnesses.
\[
\begin{array}{c|cccccc}
 P&P_1&P_2&P_3&E&E&E\\
 L&L_1&L_2&L_3&L_1&L_2&L_3\\ \hline
 Q&P_3&P_3&P_1&P_2&P_1&P_2\\
 H&L_2&L_1&L_2&H_2&H_1&H_2
\end{array}
\]
All listed incidences hold in a normalized frame. Conversely the six
tests force the frame conditions before normalization. For $X_s\in L_2$
the only additional test is $X_s\ne P_1=L_2\cap L_3$.

\smallskip
\noindent\emph{The fibre.}
Use the rows and columns of any pinned $I_2$ as pivots. Each remaining
entry equals the product of its two coordinate vectors, by the bordered
$3$-minor. Thus the matrix determines a factorization over any base
ring. A point row $(x,y)$ gives $[x:y:1]$ and a line column $(a,b)^t$
gives $[a:b:-1]$. Every label has a unit incidence, and the identity
tests force the required distinctions. Normalizing the projective
frame therefore recovers the original solution together with an
origin $o$ and a line at infinity $h$.

Conversely take these data in
$X\times\mathbf P^2\times(\mathbf P^2)^\vee$. Exclude the incidences
\[
 o\in h,\qquad o\in\ell,\qquad P\in h,\qquad
 o\in\overline{PQ},\qquad \ell\cap\ell'\in h,
\]
where $P,\ell$ run over all labels and the last two conditions use
only tested pairs. In an affine basis at $o$, all labels now have the
above normalizations. The last two exclusions make the paired
vectors bases, so inversion gives the unique dual tests. These
formulas are regular on the open. Changes of affine basis act
contragrediently on the two factors and leave every entry fixed.
Thus the local constructions glue and are inverse to recovery
over arbitrary rings. The open meets each geometric fibre densely,
and each infinite field admits the required choices by finite
avoidance. This proves smoothness, surjectivity and the function
field assertion.

\smallskip
\noindent\emph{An integral completion of rank three.}
Give $P_1,P_2$ colour zero and $P_3,E$ and the scalar labels colour
one. Give $L_2,H_2$ colour zero and $L_1,L_3,H_1$ colour one.
All tested pairs have opposite colours. Extend the colouring
arbitrarily to unused labels and assign
\[
 r_P=(s_P,0,1),\qquad c_L=(0,t_L,1)^t
\]
using these colours. All incidences have value one, and a unit minor
on each tested pair gives integral dual vectors. No pins join two
auxiliary labels. Rank two over $\mathbb F_2$ would require four
distinct nonzero frame rows in a plane with only three nonzero
vectors. Reduction modulo two now proves the integral lower bound.
\end{proof}

Thus all singularity types occurring on affine schemes of finite type over $\Z$ occur up
to smooth equivalence on binary-prescription rank-two completion schemes, including
nonreduced types. For instance, one may take $X=\operatorname{Spec}\Z[t]/(t^n)$ for any
$n\ge2$, or take an affine open on a smooth geometrically integral curve of arbitrarily
large genus. The proof retains the scalar readout in both cases.

The polynomial-time equivalence with feasibility follows in the reverse direction by
writing a width-two factorization as simultaneous quadratic equations. Over $\mathbb R$,
real polynomial feasibility is $\exists\mathbb R$-complete \cite{Comp}; strict
inequalities can also be encoded by $a u^2=1$. The projective arithmetic follows the
classical von Staudt construction underlying Mn\"ev universality, whose scheme form for
projective incidence spaces is due to Lee and Vakil \cite{LV}; the passage to exact binary
pins in ordinary rank two is the ingredient used here.

Over $\mathbb R$ the rank-two versus rank-three gap gives $\exists\mathbb R$-hardness of
returning a feasible rank within any fixed multiplicative factor strictly below $3/2$.
Padding by entirely prescribed zero rows or columns gives square inputs when required.
This bears on the approximation and independent-variable questions recorded in
\cite[A16]{Comp}. Shitov's earlier rank-three theorem already implies hardness for factors
strictly below $4/3$; our exact gap starts at two.

\begin{corollary}\label{cor:pointed}
Let $X$ be affine of finite type over $\Z$ and $x\in X$ have infinite
residue field $k$. There is a binary rank-two completion $B$ over $k$
above $x$ with
\[
  \widehat{\mathcal O}_{V_M,B}\simeq
  \widehat{\mathcal O}_{X,x}[[u_1,u_2,u_3,u_4]] .
\]
For the same matrix, over every local ring $A$ with infinite residue
field, every $A$-point of $X$ lifts to a completion. This includes
nonreduced local rings and requires no Henselian hypothesis.
\end{corollary}
\begin{proof}
Choose an affine product chart through a rational point in the open
fibre of Theorem~\ref{thm:field}. The four affine coordinates can be
lifted independently. Over a local base every open containing the
closed point contains the whole spectrum. Translating the four lifts
of the residue coordinates to zero gives the completed local ring.
\end{proof}
\begin{corollary}\label{proper:four}
Every smooth projective geometrically integral $\Q$-variety $Y$ gives a
binary-prescription rank-two completion variety having $Y\times\mathbf P^4$ as a smooth
projective birational model. In particular such smooth projective models can have adelic
points surviving the \'etale Brauer--Manin obstruction and have no rational points.
\end{corollary}
\begin{proof}
Take a dense affine open of $Y$, spread its equations over $\Z$, and apply the theorem on
the generic fibre. The resulting function field is $\Q(Y)(t_1,t_2,t_3,t_4)$. The product
$Y\times\mathbf P^4$ has exactly this function field. For Skorobogatov's surface \cite{Sk}
use its adelic point surviving the Brauer--Manin obstruction. For the \'etale
Brauer--Manin assertion take Poonen's smooth projective variety over $\Q$ \cite{Po}.

A rational point of $\mathbf P^4$ gives a section of the projection to $Y$. Functoriality
sends the indicated adelic point along the section into the corresponding obstruction set
of the product: for a finite \'etale torsor, pull the torsor and each Brauer class on a
twist back along the section. Projection to $Y$ rules out a rational point on the product.
These conclusions concern the smooth projective model.
\end{proof}

\begin{corollary}\label{cor:hasse}
There is a polynomial-time reduction from rational polynomial feasibility to
$\mr_{\Q}(M)=2$ on binary-prescription instances promised to have $\mr_{\Q_v}(M)=2$ at
every place $v$ of $\Q$, $\mr_{\Q}(M)\in\{2,3\}$ and $\mr_{\Z}(M)=\mr_{\F_2}(M)=3$. An
explicit integral width-three factorization accompanies the input. Rational rank-two
completion is computably enumerable complete even on this promise.
\end{corollary}
\begin{proof}
Given a rational polynomial equation $f=0$ after clearing denominators, apply the construction to
\[
 f(\mathbf x)(T^2-13)(T^2-17)(T^2-221)=0 .
\]
Over $\Q$ none of $13,17,221$ is a square. Over $\mathbb R$ they all are. At an odd prime
away from $13,17$, at least one of $13,17,221$ is a nonzero square modulo that prime by
multiplicativity of the quadratic character, and a simple root lifts by Hensel's lemma. At
$13$, use $17\equiv4$; at $17$, use $13\equiv8^2$; at $2$, use $17\equiv1\pmod8$. Each
completed field therefore supplies a root whatever $f$ is.

Combine rational equations by a sum of squares before adjoining
this factor. Theorem~\ref{thm:field} now gives the exact ranks.
The completeness assertion follows from the next theorem with $A=\Q$.
\end{proof}

\begin{theorem}[Binary completion over rational algebras]\label{field:algebras}
Fix a nonzero finitely generated commutative $\Q$-algebra $A$.
Deciding whether a binary partial matrix admits an $A$-completion
with vanishing $3$-minors is computably enumerable complete.
This holds with a pinned $I_2$, an explicit integral width-three
completion, minimum rank three over $\Z$ and $\F_2$, and minimum
rank two over every $\Q_v$. The same problem with width-two
factorizations has the same complexity.
\end{theorem}
\begin{proof}
Choose a maximal ideal with number field residue $K$ by Zariski's
lemma. We use a finite integer polynomial system $G(x,y)=0$
defining $\Z$ in $K$ with rational witnesses for integer inputs
\cite[Theorem~A and \S4.4]{BB}. Indeed, expand the witnesses of
a Diophantine definition in a rational basis of $K$ and equate
each basis coefficient to zero, clearing denominators. At an
integer input the basis coordinates are rational. Conversely,
even a $K$-solution of the coordinate equations recombines to a
solution of the original system.

Choose distinct primes $\ell,m$ unramified in $K$, with
$\ell\equiv1\bmod 8$ and $m\equiv1\bmod 8\ell$, by Dirichlet's
theorem. Put
\[
 h(Z)=(Z^2-\ell)(Z^2-m)(Z^2-\ell m).
\]
Each radicand has odd valuation somewhere in $K$. Yet $h$ has a
root in every $\Q_v$. At $2$ and infinity use $\ell$, at $\ell$
use $m$, and at $m$ use $\ell$ by quadratic reciprocity.
At any other prime at least one radicand is a nonzero square
modulo the prime, so Hensel's lemma applies.

For an integer polynomial $f(x)$, form the system consisting of $f$
and a copy of $G$ for each variable. Multiply every equation by
$h(Z)$, with a common $Z$, to obtain $X$. Then
\[
 f^{-1}(0)(\Z)\ne\varnothing
 \ \Longrightarrow\ X(\Q)\ne\varnothing
 \ \Longrightarrow\ X(A)\ne\varnothing
 \ \Longrightarrow\ X(K)\ne\varnothing
 \ \Longrightarrow\ f^{-1}(0)(\Z)\ne\varnothing .
\]
The first and last implications use the rational witnesses and
$0\notin h(K)$, respectively. The same chain holds with the
completion scheme of Theorem~\ref{thm:field} in place of $X$,
since rational solutions lift and $K$-completions project. The
factor $h$ supplies all local solutions. The pinned minor gives
a width-two factorization by the bordered minor identities.
The Davis--Putnam--Robinson--Matiyasevich theorem proves hardness.
Enumeration in a finite presentation of $A$ and ideal membership
over $\Q$ prove the upper bound.
\end{proof}

\section{Integral completion}
The classification below records the decision problems for binary
data. Theorem~\ref{size:optimal} gives the same rank-two complexity
for unrestricted integer data and the sharp size of witnesses.

\begin{theorem}\label{thm:rank}
For arbitrary finite partial integer matrices, the decision problem $\mr_{\Z}(M)\le2$ is
decidable. For every fixed finite alphabet of prescribed integers the problem belongs to
$\mathrm{NP}$. For prescribed entries in $\{0,1\}$ the following classifications hold.
\begin{center}\normalfont
\begin{tabular}{lll}\toprule
Rank bound & Decision problem & Witness or reduction\\\midrule
$1$ & polynomial time & supports of nonzero rows and columns\\
$2$ & $\mathrm{NP}$-complete & bounded determinant relations and graph colouring\\
fixed $r\ge3$ & c.e.-complete & integer arithmetic in affine coordinates\\\bottomrule
\end{tabular}
\end{center}
The hardness in rank two holds on partial matrices with precisely one prescribed zero and
one prescribed one per column, all having rational minimum rank two.
\end{theorem}

Shitov \cite[Corollary 12]{Shitov} proved finite rank-three universality over integral
domains. The extra restrictions on prescribed entries follow directly from the gates in
Section~\ref{sec:gates}. Rank two over the integers involves the geometry of primitive
lattice vectors and the free subgroups of $\SL_2(\Z)$. Peeters \cite{Peeters} uses graph
colourings for finite-field orthogonal representations. Related hardness results for real
low-rank matrix completion and positive semidefinite completion appear in \cite{Hardness}.
Our input has ordinary rectangular rank, with the unknown values independently assigned at
every missing position.

For a finite integral matrix of rational rank $d$, its column module in $\Z^h$ is a free
abelian group of rank $d$. Taking a basis of this group gives an integral factorization of
width $d$. In particular, after padding by zeros and rotating each column coordinate
vector by $(a,b)\mapsto(-b,a)$, a width-two factorization is a collection of planar
vectors for which each specified matrix entry is a prescribed signed determinant. The
labels on rows and columns are separate. No anchor, primitivity or normalization condition
is needed for this equivalence.

\par\Needspace{8\baselineskip}
\begin{question}[Inverting one prime]\label{q:dyadic}
Is there an algorithm deciding whether a finite partial matrix with
entries prescribed in $\{0,1\}$ has a completion of rank at most two
over $\Z[1/2]$? The proof of Theorem~\ref{size:optimal} controls the contents of the factors
over $\Z$. Here even a determinant equal to one permits opposite
powers of two on its two factors. Can the relative valuations in a
whole connected component be bounded effectively?
\end{question}

\section{Fixed areas on the integer plane}
For $k\in\Z$ let $D_k(u,v)$ mean $\det(u,v)=k$. Monadic second-order logic permits
quantification over arbitrary subsets of the universe, as well as over elements. A formula
has finite length, so it mentions finitely many predicates and constants.

\begin{theorem}\label{thm:mso}
The full monadic second-order theory of $(\Z^2;(D_k)_{k\in\Z})$ with named lattice vectors
is decidable uniformly in the finite formula and these coordinates. The conclusion also
holds with a predicate for primitive vectors.
\end{theorem}
\begin{proof}
Let $G=\SL_2(\Z)$, $e=(1,0)^t$, and $P=\operatorname{Stab}_G(e)=\langle U\rangle$, where $U=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$. The orbit $Ge$ consists of all oriented primitive vectors. If $u=he$ and $v=le$, then $\det(u,v)$ is the lower left entry of $h^{-1}l$. Put $S_k=\{g\in G:g_{21}=k\}$. Thus
\[
 S_0=P\cup(-I)P,\qquad
 S_k=\bigcup_{\substack{a\bmod |k|\\ (a,k)=1}}P g_{a,k}P\quad(k\ne0).
\]
Here $g_{a,k}$ is any integral determinant-one matrix with first column $(a,k)^t$,
obtained by B\'ezout. Indeed the first column of an element of $S_k$ has this form after
left multiplication by a power of $U$, and matrices with equal first column differ on the
right by $P$. Every indicated language is rational, meaning a finite automaton can specify
words for all of its elements in a fixed finite symmetric generating set of $G$.

An atom $h^{-1}l\in S_k$ says there is an automaton-accepted labelled path from $h$ to $l$
in the right Cayley graph of $G$. Such a path relation is monadically definable. For one
accepting state $f$, quantify over one set per state, closed under all labelled
transitions and containing $h$ at the initial state, and require $l$ at $f$. This tests
reachability of $(l,f)$ in the product automaton; take the disjunction over accepting
states. The same applies to $h^{-1}l\in P$. The primitive-vector structure therefore has a
one-dimensional interpretation with quotient $G/P$.

For a formula on the entire plane, let $C$ consist of $1$, the positive contents of the
nonzero named vectors, and all positive divisors of the nonzero $k$ mentioned. Model each
vector of content $a\in C$ by a separate copy of $G/P$. In addition take one copy of $G$,
without quotienting it: for each direction $ge$, the fibre $gP$ is countably infinite, so
it labels precisely as many elements as the unused contents in that direction.

Add a singleton for the origin. On two active sorts of contents $a,b$, a nonzero $D_k$ is
empty unless $ab\mid k$, and otherwise uses $S_{k/(ab)}$. It vanishes whenever an
unused-content element or the origin occurs. For $D_0$ the origin pairs with everything;
otherwise take $S_0$ on the primitive directions. This gives the correct finite reduct,
including equality. The content-one sort is exactly the primitive predicate.

An arbitrary subset of this finite union is represented by one monadic set per sort,
saturated under right $P$ on the quotient sorts. Thus the interpretation translates full
monadic quantification effectively. The origin is represented by the identity in one
singleton sort. Constants have computable word representatives, and the Cayley graph can
be rooted at the identity. Indeed a root-free sentence may existentially choose a root
because left translation is transitive and preserves all labelled edges.

The group $\SL_2(\Z)$ is virtually free: its quotient by $\{\pm I\}$ is $C_2*C_3$, and the
inverse image of a torsion-free finite-index free subgroup splits over that free group.
The resulting free complement has finite index. The Muller--Schupp theorem \cite{MS} gives
decidability for the labelled Cayley graph of a fixed finitely generated virtually free
group. The finite factorization observation now proves uniform decidability in
Theorem~\ref{thm:rank}.
\end{proof}

\begin{proposition}\label{prop:tree}
With the two fixed-value predicates $D_0,D_1$ and finitely many named vectors, the plane
interprets the monadic theory of the full binary tree. Consequently the decidability bound
in Theorem~\ref{thm:mso} has the full strength of Rabin's tree theory.
\end{proposition}
\begin{proof}
A vector is primitive if it has determinant one with some vector. Quotient the primitive
vectors by $D_0$, identifying $u$ with $-u$. Adjacency given by determinant $1$ in either
orientation makes the quotient the Farey graph on $\Q\cup\{\infty\}$. All set quantifiers
translate to saturated monadic sets. Name the slopes $0,1,\infty,-1$. Removing $0,\infty$
leaves exactly two components, the positive and the negative rationals.

No edge crosses the two open intervals, since for $a,b,c,d\ge1$ one has $ad+bc\ge2$.
Connectivity on either side follows by the Euclidean algorithm, or by successive mediants.
The same two-component property holds after removing any adjacent pair, by a unimodular
change of basis.

For adjacent $u,v$ in the closed positive interval from $0$ to $\infty$, there are exactly
two common neighbours. In primitive coordinates relative to this unimodular basis their
coefficients are $(1,1)$ or $(1,-1)$, up to overall sign. Define $w$ to be the common
neighbour in the component of the graph minus $u,v$ that excludes $-1$. It is the mediant
of $u,v$, using their nonnegative representatives. Connectivity after deleting two
vertices is monadically definable by quantifying node sets closed under adjacency. Thus
this ternary relation on the closed positive interval is monadically definable.

For a primitive $(a,b)$ with $a,b>0$, the ordered parents are
$(c,d),(a-c,b-d)$, where
\[
  cb-da=1,\qquad 1\le c\le a,\qquad 0\le d<b .
\]
Indeed $cb\equiv1\pmod a$ fixes $c$ uniquely in the indicated range
(also for $a=1$), then $d=(cb-1)/a$. Recursive subdivision reaches
each rational because subtraction in the bounding unimodular basis
decreases the sum of its two positive coefficients until both are one.

The children of a mediant $w$ with bounds $u,v$ are the mediants of
$(u,w)$ and $(w,v)$. This defines the rooted binary tree with root $1$.
A monadic set selecting one child per vertex orders the children,
and all such expansions are isomorphic.

In the reverse direction, the finite-index free subgroup construction in
Lemma~\ref{lem:short} represents the Cayley graph of $G$ on finitely many copies of a free
Cayley tree. Multiplication by each generator changes the copy and appends a word from a
fixed finite list. The rooted free Cayley tree is monadically interpretable in the binary
tree by coding its reduced words in equal-length binary blocks, with the prefix and
successor tests given by finite automata. This also gives a direct reduction of each
theory in Theorem~\ref{thm:mso} to Rabin's tree theory \cite{Rabin}.
\end{proof}

\section{Short certificates for integral completion}
Fix a finite collection of prescribed integers $K$. In a factorization, a nonzero row or
column vector incident with a nonzero entry has positive content dividing an element of
$K\setminus\{0\}$. A vector incident only with prescribed zeros can be set to zero.
Consequently we need only a fixed finite list of contents. The primitive directions then
have constraints $g_i^{-1}g_j\in S_d$ from a fixed finite list. We give the witness bound
explicitly.

\begin{lemma}\label{lem:short}
Let $G$ be a fixed finitely generated virtually free group and let $R_1,\ldots,R_t$ be
fixed rational subsets. If finitely many constraints $g_i^{-1}g_j\in R_{a(i,j)}$ on $N$
group variables are jointly soluble, they have a solution with each $g_i$ of word length
$O(N)$. The implicit constant depends on $G$ and the listed subsets.
\end{lemma}
\begin{proof}
Fix a finite-index free subgroup $H$ with a free basis, and right coset representatives
$s$. In an existing solution write $g_i=u_i s_i$, $u_i\in H$. We keep the $s_i$. The
required constraints become
\[
          u_i^{-1}u_j\in (s_i R_{a(i,j)}s_j^{-1})\cap H .
\]
The resulting list of rational subsets of $H$ is finite. To see rationality, read a word
for the shifted language in the finite coset graph of $H$. The Schreier transition from a
representative $s$ along a generator $a$ emits the fixed $H$-word for $sa(s')^{-1}$, with
$Hs'=Hsa$. Accept words ending at $H$. This finite transduction gives a rational language
of representatives in the free basis. By Benois's theorem \cite{Benois} the reduced
representatives form a regular language. Equivalently one can saturate a finite automaton
by empty transitions for every path label freely reducing to the identity, and restrict
its language to reduced words.

Take the finite subtree in the free Cayley tree spanned by the identity and the $u_i$.
Mark these vertices and every branch vertex. There are $O(N)$ marked vertices and $O(N)$
segments with marked ends and unmarked interiors. Orient segments away from the root. Fix
deterministic automata for the finite list of regular reduced-word languages. Record for
each nonempty segment word its first and last letters and the state transformations
induced by the segment word and by its inverse on every automaton.

Only finitely many records are possible. Replace the segment word by a shortest nonempty
reduced representative of the same record. All new lengths are bounded by a constant. The
unchanged boundary letters ensure that paths between marked vertices remain reduced and
that distinct child edges still start in different directions. Every automaton has the
same transition on the path between $u_i$ and $u_j$ before and after replacement. Thus the
new marked nodes solve the constraints and each lies at distance $O(N)$ from the root.
\end{proof}

For $G=\SL_2(\Z)$ the first column of an element of word length $O(N)$ has entries with
$O(N)$ bits, since multiplying by a fixed generator changes the maximum column norm by at
most a fixed factor. Multiplication by a content from the fixed finite list preserves this
bit bound. A verifier checks the prescribed scalar products in polynomial time. This
proves membership in $\mathrm{NP}$ for each fixed alphabet. The constants in
Lemma~\ref{lem:short} depend on the alphabet.

\subsection{Arbitrary integer entries}

A long common prefix can be deleted from two words without changing
their determinant. After their first disagreement the determinant
controls how much of each word must be kept.

\begin{theorem}[Optimal bit bound]\label{size:optimal}
Let $n$ be the total number of rows and columns, and let the prescribed
integers have absolute value at most $D\ge1$. Every integrally soluble
rank-at-most-two instance has a width-two integral factorization with
$O(n\log(1+D))$ bits per coordinate. The same bound for the largest
entry of a completed matrix is optimal up to an absolute factor.
In particular, rank-at-most-two completion over $\Z$ is
$\mathrm{NP}$-complete with binary-encoded integers of unrestricted size.
\end{theorem}
\begin{proof}
Rotate the column factors as in Section~2. Set vectors incident
only with zero pins to zero. Each remaining vector has content
at most $D$. Keep these contents and work with primitive vectors.
The prescribed signed determinants on them are integers of
absolute value at most $D$.

Work in one connected component of the graph of prescribed pairs.
By a common unimodular change of basis and individual signs we may
put all its primitive vectors in the strictly positive quadrant.
Indeed choose a primitive linear form nonzero on all the vectors,
complete it to a determinant-one pair and add a sufficiently large
multiple of the first form to the second. Record the signs.
Each positive primitive vector has a unique expression
$W(1,1)^t$ in the two letters
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 V=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
\]
Successive subtraction of the smaller coordinate from the larger
recovers the word from the left.

Delete the longest common prefix. In the resulting prefix tree
mark the root, the given words and all branch points. In each
segment between consecutive marks keep the first letter separate.
In the remaining word replace each run of more than $D$ identical
letters by a single letter.

To check a prescribed determinant cancel the common prefix of
the two words. Equal words give zero. Otherwise the absolute values
are given, up to interchanging the two words, by
\[
\begin{aligned}
 |\det((1,1)^t,U(x,y)^t)|&=x,\\
 |\det((1,1)^t,V(x,y)^t)|&=y,\\
 \det(U(x,y)^t,V(u,v)^t)&=xu+xv+yv .
\end{aligned}
\]
The first two signs are negative and positive respectively.
The separating letters are unchanged. Each displayed value is a
polynomial with nonnegative integral coefficients in the run
lengths of the suffixes, since $U^a$ and $V^a$ have this property.
A value at most $D$ cannot involve any length exceeding $D$, as
all lengths are positive. Thus every prescription is preserved.

Each segment separates some prescribed pair by connectivity.
For the endpoint below the segment, the suffix in the preceding
calculation contains the entire segment after its first letter.
The suffix vector has some coordinate at most $D$. Nonnegative
letters only increase coordinates, so the shortened segment tail
applied to $(1,1)^t$ has smaller coordinate at most $D$.
Its initial run has length at most $D$, hence the larger coordinate
is at most $D(D+1)$. This bounds the matrix entries of the tail
by its row sums. Restoring the first letter costs a factor of at
most two. There are $O(n)$ segments, so their products, and then
the vectors with contents and signs restored, have the asserted
bit size. This gives membership in $\mathrm{NP}$.

For sharpness use block rows and columns indexed by $0,\ldots,m$.
Prescribe $I_2$ on the diagonal and
$A=\left(\begin{smallmatrix}D&1\\1&0\end{smallmatrix}\right)$
immediately below it. Writing the blocks as $R_iC_j$ forces
$C_j=R_j^{-1}$ and $R_{i+1}=AR_i$. The integral choice $R_i=A^i$
works since $\det A=-1$. The corner block $A^m$ is forced, and
$(A^m)_{11}\ge(D^2+1)^{\lfloor m/2\rfloor}$.
The graph construction below gives $\mathrm{NP}$-hardness.
\end{proof}

\section{Chromatic number through one partial matrix}
For a finite loopless graph $\mathcal G$ containing an edge, make a partial matrix
$M_{\mathcal G}$ with one row per vertex and two columns per edge $ij$. In rows $i,j$ the
columns are $(1,0)^t$ and $(0,1)^t$. All other positions are unspecified.

\begin{theorem}\label{thm:chrom}
Let $R=\Z[S^{-1}]\ne\Q$ and let $p$ be the least prime not inverted in $R$. Then
\[
 \mr_R(M_{\mathcal G})
     =\min\left\{r:\chi(\mathcal G)\le\frac{p^r-1}{p-1}\right\}.
\]
The formula with $p$ also holds over $\Z_p$. Over a field $\F_q$ it holds with $q$ in
place of $p$. Over every infinite field the minimum rank is two.
\end{theorem}
\begin{proof}
Reducing a rank-$r$ completion modulo $p$ leaves rank at most $r$, since all its
$(r+1)$-minors vanish. In any width-$r$ factorization over $\F_p$ the row vectors at the
endpoints of an edge are linearly independent: their two distinguished columns exhibit a
right inverse for this pair of rows. Thus the incident vertices are properly coloured by
their directions in $\mathbf P^{r-1}(\F_p)$. Isolated vertices can be coloured arbitrarily.

Conversely lift every projective direction to a vector whose first nonzero coordinate is
$1$ and whose subsequent coordinates belong to $\{0,\dots,p-1\}$. Any two different such
vectors have two coordinates in which their minor is a unit in $R$. When their pivots
differ, the two pivot columns have determinant $1$ up to sign. When the pivots agree, use
that pivot and another differing coordinate; the determinant is a nonzero integer of
absolute value less than $p$.

The definition of $p$ makes it invertible. This works also over $\Z_p$. Given a proper
colouring by these directions, invert the indicated two-by-two submatrix on each edge and
pad its inverse by zeros to give the two prescribed column vectors. Assigning all
remaining entries by scalar products completes the matrix. Over $\F_q$ independent row
pairs directly admit their two dual columns. Over an infinite field choose arbitrarily
many distinct directions in dimension two. Every edge already pins an identity minor.
\end{proof}
In particular $\mr_{\Z}(M_{\mathcal G})=\lceil\log_2(\chi(\mathcal G)+1)\rceil$.
Recognition of integral minimum rank two therefore includes 3-colourability. The reduction
is polynomial and every column has exactly the two stated pins. For rank one over the
binary alphabet every row or column incident with a $1$ has a nonzero factor, so no zero
may occur at their intersections. Conversely assign $1$ to these factors and $0$ to the
others. This proves the rank-one and rank-two claims in Theorem~\ref{thm:rank}.

\section{Two ways in which integer arithmetic appears}\label{sec:gates}
\begin{proof}[Proof of Theorem~\ref{thm:rank} for $r\ge3$]
Pin $I_3$, so a row and a column pair by their visible coordinates.
For a scalar use $A(s)=(s,0,1)$. Pairing it to zero with
$(1,1,*)$ and $(1,0,*)$ fixes both stars at $-s$.
Orthogonality to the first column fixes $(0,s,1)$, which in turn
fixes $(0,1,-s)$. The last two coordinate tests therefore force any
row $(s,t,1)$. Pairing $(1,t,1)$ to zero with $(*,1,0)$ fixes
the star at $-t$. The only remaining pins are
\[
 (s,t,1)(1,1,-u)^t=0\iff s+t=u,\qquad
 (s,u,1)(-t,1,0)^t=0\iff st=u .
\]
With fresh labels these equations encode integer polynomial systems
using only zeros and ones. The Davis--Putnam--Robinson--Matiyasevich
theorem gives hardness and enumeration gives membership. A disjoint
identity block of order $r-3$ with zero cross blocks shifts the
rank bound to $r$.
\end{proof}

There is a second threshold on the very same plane as Theorem~\ref{thm:mso}. Let
$e_2=(0,1)^t$ and allow the extra ternary predicate
\[
               C(u,v,w)\quad\Longleftrightarrow\quad
               \det(u,v)=\det(w,e_2).
\]
\begin{theorem}\label{thm:compare}
The positive existential theory of the integer plane expanded by $C$ and the two unit
coordinate vectors is c.e.-complete, already when variables range only over primitive
lattice vectors. The full monadic second-order theory of the expansion is effectively
equivalent to full second-order arithmetic.
\end{theorem}
\begin{proof}
Represent the integer $x$ by $U_x=(x,1)^t$, recognized by $D_1(e_1,U_x)$, and use the
auxiliary chart $V_y=(1,y)^t$ recognized by $D_1(V_y,e_2)$. The equality
$\det(e_1,V_y)=\det(U_y,e_2)$ copies $y$ into the second chart. The two equations
\[
         \det(U_z,U_x)=\det(U_y,e_2),\qquad
         \det(U_x,V_y)=\det(U_w,e_2)
\]
give $z=x+y$ and $w=xy-1$, respectively. With the first operation and the named scalar $1$
(specified by both coordinates), the second defines multiplication. All vectors in the
construction are primitive. Enumeration proves the upper c.e. bound. Quantifying a monadic
subset of the first chart quantifies an arbitrary subset of the integers, so full
second-order arithmetic interprets into the expanded theory. In the other direction, pairs
of integers and subsets of pairs are effectively coded in full second-order arithmetic,
where the displayed relations are arithmetical.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[One shared determinant]\label{q:shared}
Allow a third symbol $t$ in a binary partial matrix. All occurrences
must be filled with the same freely chosen integer. Is rank-two
completion over $\Z$ then computably enumerable complete? More
generally, what is the least fixed number of shared integers that
suffices? In the area interpretation just proved, different uses of
the comparison relation can carry different values.
\end{question}

\end{document}